\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,textwidth=151mm,textheight=232mm,centering,headheight=14pt,headsep=13pt]{geometry}
\usepackage{microtype,booktabs,xcolor,tikz,enumitem}
\definecolor{ink}{RGB}{18,69,99}
\usepackage[colorlinks=true,citecolor=ink,linkcolor=ink,urlcolor=ink,
            pdfauthor={Wei Li},pdftitle={A Constant-Factor Approximation for Budgeted Santa Claus},
            pdfsubject={Approximation algorithms and combinatorial optimization}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\pagelabel}{\small\textsc{Budgeted Santa Claus}}
\setlist[enumerate]{leftmargin=*,topsep=4pt,itemsep=3pt,parsep=0pt}
\setlist[itemize]{leftmargin=*,topsep=4pt,itemsep=2pt,parsep=0pt}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\bigset}{\mathcal{H}}
\newcommand{\smset}{\mathcal{S}}
\newcommand{\players}{\mathcal{P}}
\newcommand{\items}{\mathcal{J}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\doi}[1]{\url{https://doi.org/#1}}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\cost}{cost}
\newcommand{\ov}{\gamma}
\title{A Constant-Factor Approximation for Budgeted Santa Claus}
\author{Wei Li}
\date{}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}%
  \begin{center}
    \begin{minipage}{.86\linewidth}
       \centering\LARGE\bfseries\@title\par
    \end{minipage}\par
    \vspace{12pt}
    {\large\@author\par}
  \end{center}
  \vspace{2pt}}
\makeatother
\begin{document}
\maketitle

\begin{abstract}
In Budgeted Santa Claus, each of $n$ indivisible items has a common value, but
the cost of assigning it depends on the recipient. The objective is to
maximize the minimum value received by a player subject to a single
budget on total assignment cost. Rohwedder, Rouhani, and Wennmann gave
a randomized logarithmic approximation and asked whether the loss could
be reduced. We give a Las Vegas $61$-approximation and a deterministic
$96$-approximation. Both algorithms respect the original budget.

We round a compact linear relaxation by deciding which players receive
a large item and which must share the small items. We measure the
competition for small items by the value of the overlap between
requests. Both algorithms control the total overlap faced by each
player who still needs small items. The randomized algorithm uses
partial resampling with subsets drawn without replacement. It also
uses the sign that determines whether a player still needs small
items after a rounding step. The deterministic algorithm groups
coefficients by magnitude and applies a deterministic local lemma
with exact conditional probabilities. Both methods produce a
distribution of polynomial support that preserves every assignment
marginal and guarantees the value bound in every outcome. Its
cheapest outcome respects the budget. For fixed requests we also
prove a tight $\Theta(\log n/\log\log n)$ worst-case loss for scaling
all requests by a single factor.
\end{abstract}


\section{Introduction}\label{sec:intro}

Suppose a planner distributes indivisible supplies among several sites.
The value of a shipment is the same at each site, but the cost of
delivery depends on the destination. The planner wants to maximize the minimum
value delivered to any site. Even a
single limit on total delivery cost couples the decisions across sites.
Using an expensive route to give one site a valuable item may rule out
the only affordable way to serve several other sites.

Formally, let $\players$ be a set of $m\ge 1$ players and $\items$ a
set of $n$ items. Each item $j$ has value $v_j\ge0$. Assigning it to
player $i$ costs $c_{ij}\ge0$. We may forbid individual assignments.
An allocation consists of pairwise disjoint sets $S_i$ of items assigned
to their eligible recipients. Items may remain unassigned. For a budget
$B\ge0$, the problem is to compute
\begin{equation}\label{eq:objective}
 \OPT=\max_{(S_i)}\ \min_{i\in\players}\sum_{j\in S_i}v_j
 \quad\text{subject to}\quad
 \cost(S):=\sum_{i\in\players}\sum_{j\in S_i}c_{ij}\le B .
\end{equation}
We assume rational input data encoded in binary. A factor $\alpha$ means
that every player receives value at least $\OPT/\alpha$.

Rohwedder, Rouhani, and Wennmann~\cite[Theorem~3]{RRW} gave a randomized
$O(\log n)$-approximation for this problem. In their concluding section
they asked whether one can improve the value guarantee. They also asked
whether one can obtain constant factors if one is allowed to exceed
the budget by a constant factor. Our main result answers both questions.

\begin{theorem}\label{thm:main}
Budgeted Santa Claus admits a Las Vegas $61$-approximation in expected
polynomial time and a deterministic $96$-approximation in polynomial
time. Every allocation returned by either algorithm costs at most $B$.
\end{theorem}

The randomized proof uses the partial resampling theorem of Harris
and Srinivasan~\cite{HS}. For the deterministic algorithm we use
Harris's deterministic local lemma~\cite{Harris}. Both proofs work
with scalar inequalities.

For player-dependent values, we give a separate spectral argument
for networks with vector labels on arcs entering a common sink.
When each item has the same role for all eligible players at the
target, interlacing gives an existential factor of $64$. A
deterministic factor of $209$ for this extension uses the matrix
signing preprint of Jadbabaie, Saberi, and Sra~\cite{JSS}. We
also treat a bounded number of exceptions to the common role
condition (Section~\ref{sec:mixed}).

\subsection{Why the most contested item can be misleading}

Fix a target value $T$ and measure item values in units of $T$. A
fractional solution lets a player take a single large item or request
one unit of value in small items. Write $p_i$ for the fraction of the
second option and $u_{ij}$ for the share of item $j$ that player $i$
would request under that option. With $d_j=v_j/T$, the request
satisfies $\sum_j d_j u_{ij}=1$. The item capacities give
$\sum_i p_i u_{ij}\le1$.

Once we choose a set $R$ of players to take the second option, the
demand for item $j$ becomes $t_j=\sum_{i\in R}u_{ij}$. Dividing all
requests by $\max\{1,\max_j t_j\}$ respects every capacity. This
uniform reduction can be expensive even when the most contested item
is worth very little. In Section~\ref{sec:scaling} we exhibit
instances in which every choice leaves an item requested in full by
$\Omega(\log n/\log\log n)$ players. Yet in these instances a suitable
matching lets every remaining player retain half her requested value
fractionally.

We instead ask how much competition a player faces across her entire
request. Define the overlap of two requests by
\[
      \ov_{i\ell}=\sum_j d_j u_{ij}u_{\ell j}.
\]
Player $i$ faces total overlap
$\sum_{\ell\in R}\ov_{i\ell}=\sum_j d_j u_{ij}t_j$.
This quantity is an average of the item demands, weighted by the
value of each part of her request. It is at most one in the
fractional solution, with $p_\ell$ in place of membership in $R$.
If it stays at most $D$ for each selected player, scaling the shares
\emph{separately for each item} retains value at least $1/D$ per
player. Even a bound of $D$ on the largest eigenvalue of the overlap
matrix suffices, by a cut argument.

\subsection{Two ways to choose the players}

The choices of large items form a matching. We represent the matching
and the small-item options in one network. At each rounding step we
change a flow along edge-disjoint cycles. A cycle can change the
small-item options of at most two players, in opposite directions.
We choose the directions of all cycles together and retain both the
resulting flow and its reversal. This preserves the mean on every arc.

We impose discrepancy constraints only for players whose small-item
arcs are still positive. A player who loses this option never regains
it. On this shrinking set, symmetry of the overlap matrix bounds
both the row sums and the column sums of the discrepancy instance.

For the randomized algorithm we express each padded row of absolute
values as a distribution on sets of fixed size. Counting subsets
without replacement yields a discrepancy bound with summable errors.
A further saving comes from the last step at which a player may lose
the small-item option. If a single cycle determines which of two
outcomes keeps the player, we include that cycle in every resampling
for the corresponding constraint (Section~\ref{sec:random}).

For the deterministic algorithm we split each row into blocks of
entries of comparable magnitude. An entry's magnitude pays for the
probability of a violation in its block. This allows a sign to occur
in many rows with small coefficients. After rounding the coefficients
to a fine grid, a dynamic program computes the exact conditional
probabilities needed by the deterministic local lemma
(Section~\ref{sec:det}).

Both constructions preserve more information than is needed for a
single budget. For every feasible fractional point we construct a list
of allocations with rational probabilities. Each allocation meets the
value guarantee and the probability of using each assignment edge is
exactly its fractional weight. The cheapest member of the list therefore
respects the budget. Some other members may cost more. This distinction
matters when costs are highly concentrated on a few edges.

\subsection{Relation to previous work}

Already when $B=0$, costs in $\{0,1\}$ can specify an arbitrary
eligibility graph. This gives the restricted assignment version of
Santa Claus. Bansal and Sviridenko~\cite{BS} introduced the
configuration relaxation for Santa Claus. Feige~\cite{F} established
a constant integrality gap in the restricted case. Davies, Rothvoss,
and Zhang~\cite{DRZ} obtained a $(4+\varepsilon)$-approximation against
a compact relaxation. We use the cost extension of that relaxation
from~\cite{RRW}, together with the slot construction of Shmoys and
Tardos~\cite{ST}. The additional issue here is to retain a large
enough share of every selected request while paying for its edges
within one global budget.

Our flow decomposition builds on cycle rounding for bipartite
assignments~\cite{GKPS}. Cherniavskii, Kupavskii, Moiseev, and
Shekhovtsov~\cite{CKMS} study reductions
to discrepancy with hard assignment constraints. Harris and
Srinivasan~\cite[Theorem~5.2]{HS} give a discrepancy bound for matrices
with bounded absolute row and column sums. Here both bounds change
at each step. Our sampling lemma uses their general partial resampling
criterion with a different fractional hitting set. In particular, for
a row of total absolute weight $L$ the subset count is $\binom Lh$
in place of the upper bound $L^h/h!$ obtained by allowing repetitions.
The difference matters in the last few rounding steps, where $h$ is a
substantial fraction of $L$.

For player-dependent values, Bamas, Li, and
Rohwedder~\cite[Theorem~1.8, full version]{BLR} give a bicriteria
guarantee of $n^\varepsilon\operatorname{polylog}(n)$ for value and
cost, for fixed $\varepsilon>0$. Section~\ref{sec:hetero} extends our
spectral argument to player-dependent values when each item has a
consistent role at the target. In the general model one item may
suffice on its own for one player and make only a small contribution
to another. Section~\ref{sec:mixed} bounds the effect of such conflicts.

\section{The relaxation and its rounding guarantee}\label{sec:lp}
Discard zero-value items, which cannot improve the objective. In this section $T>0$ is a rational
target and $D\ge 2$ is rational. Put $d_j=v_j/T$ and partition the
items into
\[
    \bigset=\{j:d_j\ge 1/(2D)\},
    \qquad \smset=\{j:0<d_j<1/(2D)\}.
\]
We aim to give each player either one large item or a fractional share
of small items worth $1/D$ before the last rounding step. That step
loses at most the value of one small item.

We use the following normalized form of the program
in~\cite[Section~3.1, (19)--(25)]{RRW}. Let $P_D(T)$ be the set of
nonnegative $(x,z,p)$ satisfying
\begin{align}
   p_i+\sum_{h\in\bigset}x_{ih}&=1
               &&(i\in\players),\label{eq:choice}\\
   \sum_{j\in\smset} d_j z_{ij}&=p_i
               &&(i\in\players),\label{eq:mass}\\
   z_{ij}&\le p_i &&(i\in\players,\ j\in\smset),\label{eq:persp}\\
   \sum_i x_{ih}&\le 1 &&(h\in\bigset),\label{eq:bigcol}\\
   \sum_i z_{ij}&\le 1 &&(j\in\smset).\label{eq:smallcol}
\end{align}
Variables on forbidden assignment edges are fixed to zero. We keep the
linear cost
\[
   C(x,z)=\sum_{i\in\players}\left(
   \sum_{h\in\bigset}c_{ih}x_{ih}+\sum_{j\in\smset}c_{ij}z_{ij}\right)
\]
separate from $P_D(T)$. Equality in~\eqref{eq:mass} can be imposed by
scaling down the small-item shares of any player with a surplus. This
operation preserves all upper bounds and cannot increase cost.

\begin{lemma}\label{lem:necessary}
If $\OPT\ge T$, then $P_D(T)$ contains a point of cost at most $B$.
\end{lemma}

\begin{proof}
Take a feasible allocation of value at least $T$. For a player with a
large item, keep just one such item with $x_{ih}=1$ and set $p_i=0$.
For any other player set $p_i=1$. Her small items have total normalized
value $w_i\ge 1$. Give each of them a share $z_{ij}=1/w_i$ in her row.
Set all remaining entries to zero. Disjointness and nonnegative costs
give the claim.
\end{proof}

For $p_i>0$ define $u_{ij}=z_{ij}/p_i$, and for $p_i=0$ set $u_{ij}=0$.
We will repeatedly use
\begin{equation}\label{eq:requests}
  0\le u_{ij}\le 1,\qquad
  \sum_{j\in\smset} d_j u_{ij}=1\quad(p_i>0),\qquad
  \sum_{i\in\players}p_i u_{ij}\le 1 .
\end{equation}
The upper bound $u_{ij}\le 1$ comes from~\eqref{eq:persp}. It is
essential for bounding the length of each request vector.

\begin{theorem}[Exact assignment marginals]\label{thm:marginals}
For each of the following choices of $D$, every rational point
$(x,z,p)\in P_D(T)$ admits a distribution of polynomial support
on allocations of value at least $T/(2D)$, each giving at most one
large item to each player. Its assignment marginals satisfy
\begin{equation}\label{eq:marg}
 \Pr[h\in S_i]=x_{ih}\quad(h\in\bigset),\qquad
 \Pr[j\in S_i]=z_{ij}\quad(j\in\smset).
\end{equation}
The distribution can be constructed in expected polynomial time for
$D=30.5$ and in deterministic polynomial time for $D=48$.
\end{theorem}

In particular, $p_i$ is the probability that player $i$ receives
no large item, since each outcome assigns at most one such item
per player. Each value of $D$ fixes its own partition of the items and
hence its own relaxation. In the randomized algorithm the list itself
can depend on random bits. Every list produced satisfies
\eqref{eq:marg} exactly.

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Theorem~\ref{thm:marginals}]
For $D\in\{30.5,48\}$, test a positive target $T$ by solving the rational
linear program
\[
               (x,z,p)\in P_D(T),\qquad C(x,z)\le B .
\]
If infeasible, $\OPT<T$ by Lemma~\ref{lem:necessary}. If feasible, save
a rational basic solution. For any such solution, the list in
Theorem~\ref{thm:marginals} satisfies
\[
       \min_{S\text{ in the list}}\cost(S)
           \le \E[\cost(S)]=C(x,z)\le B .
\]
Thus the cheapest listed allocation suffices.

To find the target, take $Q$ to be the product of the denominators
of the values, or one if there are no items. Then $Q\OPT$ is an integer.
Start with $\ell=0$ and $r=1+\floor{Q\sum_jv_j/m}$. While $r-\ell>1$,
test $T=a/Q$ for $a=\floor{(\ell+r)/2}$. On infeasibility set $r=a$.
Otherwise set $\ell=a$ and replace the saved solution. We maintain
$r>Q\OPT$ because infeasibility is a valid certificate. At termination
$\ell\ge Q\OPT$. If $\ell=0$, return the empty allocation. Otherwise
round the last saved solution once, giving each player at least
$\ell/(2DQ)\ge\OPT/(2D)$. This argument allows the partition into large
and small items to change between tests.

The bit length of $Q$ is bounded by the sum of the input denominator
lengths. The number and size of the linear programs, and the encoding
lengths of their basic solutions, are polynomial in the input length.
Only the final rounding can require random bits.
\end{proof}

\paragraph{Complete allocations.}
If all items must be assigned, first check eligibility for every item.
Subtract the minimum eligible cost of each item from its costs and
subtract the sum of these minima from the budget. A negative remainder
certifies infeasibility. Apply the algorithm with residual costs and
assign each leftover item, including any zero-value item, to a cheapest
recipient. Completion is free in residual costs, and the total cost
shift is the same for every complete allocation~\cite[Appendix~A.1]{RRW}.

\section{Serving the selected requests}\label{sec:service}

Consider a distribution on partial large-item matchings with edge
marginals $x$. In a matching let $R$ consist of the players left
unmatched. Then $\Pr[i\in R]=p_i$. Whenever we speak of the support of
a distribution, we omit outcomes of weight zero. Thus every $i\in R$
has $p_i>0$. Fix one matching and define
\begin{equation}\label{eq:overlap}
  \ov_{i\ell}=\sum_{j\in\smset}d_j u_{ij}u_{\ell j},\qquad
  \Gamma_R=(\ov_{i\ell})_{i,\ell\in R}.
\end{equation}
The overlap matrix is positive semidefinite. For all players we have
\begin{equation}\label{eq:initial}
  0\le\ov_{i\ell}\le1,\qquad
  \sum_{\ell\in\players}p_\ell\ov_{i\ell}
      =\sum_j d_j u_{ij}\sum_\ell p_\ell u_{\ell j}\le1 .
\end{equation}

\subsection{Two sufficient bounds on the overlap}

\begin{lemma}\label{lem:service}
Suppose that $D\ge2$ and either every row sum of $\Gamma_R$ is at
most $D$, or $\norm{\Gamma_R}\le D$, where $\norm{\cdot}$ is the
operator norm. In polynomial time we can find rational shares satisfying
\begin{equation}\label{eq:shares}
  0\le y_{ij}\le u_{ij},\quad
  \sum_{i\in R}y_{ij}\le1\quad(j\in\smset),\quad
  \sum_j d_j y_{ij}=1/D\quad(i\in R).
\end{equation}
\end{lemma}

\begin{proof}
For the row-sum bound, put $t_j=\sum_{i\in R}u_{ij}$ and give player
$i$ a share $u_{ij}/\max\{1,t_j\}$. The item constraints hold. The
inequality
\[
        \frac{1}{\max\{1,t\}}\ \ge\ \frac{2}{D}-\frac{t}{D^2}
        \qquad(t\ge0)
\]
follows from $D\ge2$ for $t\le1$ and from $(D-t)^2\ge0$ for $t>1$.
Multiplying by $d_j u_{ij}$ and summing over $j$ gives player $i$
value at least $2/D-\sum_{\ell\in R}\ov_{i\ell}/D^2\ge1/D$.
Scale down each row to equality.

For the spectral bound, fix a nonempty $I\subseteq R$, write $s=|I|$,
and put $t_j(I)=\sum_{i\in I}u_{ij}$. We have
\[
 \sum_j d_j t_j(I)=s,\qquad
 \sum_j d_j t_j(I)^2=\one_I^\top\Gamma_R\one_I\le Ds .
\]
Multiply the same elementary inequality by $d_j t_j(I)$ and sum to get
\begin{equation}\label{eq:cut}
       \sum_j d_j\min\{1,t_j(I)\}\ge s/D .
\end{equation}
Send flow from a source to the players of $R$, from players to small
items, and from items to a sink. The capacities are $1/D$, $d_j u_{ij}$,
and $d_j$, respectively. Among cuts with source-side players $I$,
putting each item on its cheaper side gives minimum cut capacity
\[
       (|R|-|I|)/D+\sum_j d_j\min\{1,t_j(I)\}\ge |R|/D .
\]
This includes $I=\varnothing$. A maximum flow saturates the arcs out
of the source. Dividing the flow from $i$ to $j$ by $d_j$ gives the
desired shares.
\end{proof}

\subsection{Whole items and exact marginals}

We recall a decomposition fact that will also be used for the network
of large-item choices. A balance is outflow minus inflow.

\begin{lemma}[Decomposition in a box]\label{lem:box}
Suppose a directed network has integer balances and integer arc bounds
$\ell_e\le U_e$ with $U_e-\ell_e\le 1$. Any rational feasible flow $y$
can be written in polynomial time as a convex combination of at most
$|E|+1$ integral feasible flows.
\end{lemma}

\begin{proof}
Maintain a residual vector $r$ and mass $\tau$, initially $y$ and $1$.
While $\tau>0$, fix all arcs tight at either bound in $r/\tau$. The
remaining network has an integral feasible flow $g$ by network flow
integrality. Find one by a feasible flow computation. Remove the largest
mass $\lambda\le\tau$ for which
\[
            (\tau-\lambda)\ell\le r-\lambda g
                            \le(\tau-\lambda)U .
\]
The balances scale automatically. Each previously tight bound stays
tight. All other slacks are positive, so $\lambda>0$. Unless the mass is
exhausted, at least one new arc becomes tight. Record $g$ with weight
$\lambda$ and replace $(r,\tau)$ by $(r-\lambda g,\tau-\lambda)$.

Each limiting inequality for $\lambda$ has positive coefficient
$g_e-\ell_e$ or $U_e-g_e$, necessarily one. Thus $r$, $\tau$, and all
weights remain multiples of $1/L$, where $L$ is a common denominator
of $y$. Taking the product of the input denominators suffices. This
also bounds the bit lengths throughout the algorithm.
\end{proof}

\begin{lemma}\label{lem:complete}
Suppose a polynomial-size distribution of large-item matchings with
marginals $x$ is given, and every outcome admits shares
\eqref{eq:shares}. Given these shares, one can construct in polynomial
time a distribution as in Theorem~\ref{thm:marginals}.
\end{lemma}

\begin{proof}
Use the slot argument of Shmoys and Tardos~\cite{ST} in the covering
form used by Rohwedder et al.~\cite[Lemma~10]{RRW}. For each matching
and each $i\in R$, lay out the shares $y_{ij}$ as successive segments
in decreasing order of $d_j$. Cut the row into unit intervals, called
slots, and a tail of length less than one. Split a segment at a slot
boundary when necessary. The total number of full slots over the
players is at most $|\smset|$ by the column capacities.

Join each full slot to the items meeting it in positive length. These
lengths define a fractional matching saturating the full slots. Decompose
it by Lemma~\ref{lem:box}, using one supply unit per slot and one
unit-capacity arc from each item to a common sink. In each integral
matching give the matched items to the owners of their slots.
Every item available to a slot is worth at least the fractional value
in the next interval, including the tail, whose length is at most one.
Consequently, each player gets at least the value of the row less
the value of its first slot. This is at least $1/D-1/(2D)=1/(2D)$.
A row has a full slot because its value is $1/D$ and all its items
are worth less than $1/(2D)$. The same proof uses the values of the
individual player if they depend on the recipient.

Multiply each matching weight by the conditional weights just obtained.
Large-item probabilities are exactly $x$. The resulting small-item
probabilities $w_{ij}$ satisfy
\[
                  w_{ij}\le \Pr[i\in R]u_{ij}=z_{ij}.
\]
The discrepancy comes from reducing the requests and discarding tails.
For each small item $j$, the total deficit
$\sum_i(z_{ij}-w_{ij})$ is at most the probability
$1-\sum_i w_{ij}$ that $j$ is unused.

Represent the list as consecutive intervals in $[0,1)$ of the indicated
lengths. For item $j$, traverse the intervals on which it is unused,
in order. Assign it to successive players for lengths $z_{ij}-w_{ij}$,
splitting an interval whenever a deficit is exhausted. This introduces
at most $m$ new breakpoints per item. Refining the same interval
partition for successive items preserves all previous marginals, and
adding items never lowers anyone's value. The number of extra outcomes
is at most $m|\smset|$. All endpoints have polynomial bit length,
as one can use a common denominator given by a product of the
denominators of the initial weights and the target probabilities.
\end{proof}

\section{Rounding choices in a network}\label{sec:network}

Fix a rational $(x,z,p)\in P_D(T)$. Construct the following unit-capacity
network. Each player supplies one unit, and $t$ has demand $m$. Every
large item $h$ has a node of balance zero and an arc to $t$ carrying
$\sum_i x_{ih}$. Arc $(i,h)$ carries $x_{ih}$ whenever the assignment is
allowed. Each player with $p_i>0$ has a direct arc $(i,t)$ carrying $p_i$.
Equations~\eqref{eq:choice} and~\eqref{eq:bigcol} make this a feasible
flow $f$. Every integral flow in its support graph gives a partial
matching of players to large items and a set $R$ of players using the
direct arcs. These are precisely the players still requiring small items.

We use a common rounding procedure for both bounds in
Theorem~\ref{thm:marginals}. Let $N=(V,E)$ be any loopless directed
multigraph with integral balances, unit capacities, and a sink $t$
with no outgoing arcs. Let $f$ be a feasible rational flow. Designate
$r$ arcs entering $t$ as the arcs to be monitored. For the allocation
problem these are precisely the direct player arcs $(i,t)$.
For a flow $g$ write $\pi_i(g)=g_{it}$, with value zero for a missing
direct arc.

\subsection{A grid of polynomial size}\label{sec:grid}

Let $K$ be the least integer with
\begin{equation}\label{eq:grid}
                 K\ge12,\qquad 2^K\ge512r .
\end{equation}
Multiply the flow and the balances by $2^K$. On arc $e$ impose the
integral bounds $\floor{2^K f_e}$ and $\ceil{2^K f_e}$. Apply
Lemma~\ref{lem:box} and divide each resulting flow by $2^K$. This gives
at most $|E|+1$ feasible flows $g^{(K)}$ on the grid
$2^{-K}\mathbb Z$ with mean $f$. For every member,
\begin{equation}\label{eq:griderr}
       |g^{(K)}_e-f_e|\le 2^{-K}\quad(e\in E),\qquad
       r2^{-K}\le1/512 .
\end{equation}
The purpose of this step is to keep the output list short, even when
the input fractions have very large denominators.

\subsection{One step of the decomposition}\label{sec:exchange}

Consider one flow $g^{(k)}$ at level $k\ge1$ and put $\delta=2^{-k}$.
The arcs with odd numerator $2^k g^{(k)}_e$ form an undirected
multigraph with even degrees, since all scaled balances are even.
Partition its edges into simple cycles, allowing cycles of length two.
Traverse each cycle, adding $\delta$ to the flow on arcs traversed
forward and subtracting $\delta$ on arcs traversed backward. Either
direction preserves balances, respects capacities and makes every
numerator on the cycle even. The cycles are edge-disjoint.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.215\linewidth, y=1pt, line width=.92pt,
  vertex/.style={circle, minimum size=26pt, inner sep=1pt, draw=ink,
                 font=\large},
  terminal/.style={vertex,fill=ink,text=white},
  arc/.style={->,>=stealth,draw=ink,shorten <=1pt,shorten >=2pt},
  increase/.style={above=3pt,font=\small\bfseries,text=teal!75!black},
  decrease/.style={above=3pt,font=\small\bfseries},
  explain/.style={font=\footnotesize\sffamily}]
  \node[terminal] (leftsink) at (0,0) {$t$};
  \node[vertex] (i) at (1,0) {$i$};
  \node[vertex,rectangle,rounded corners=3pt,fill=ink!7] (h) at (2,0) {$h$};
  \node[vertex] (j) at (3,0) {$i'$};
  \node[terminal] (rightsink) at (4,0) {$t$};
  \draw[arc] (i) -- node[decrease] {$-1/2$} (leftsink);
  \draw[arc] (i) -- node[increase] {$+1/2$} (h);
  \draw[arc] (j) -- node[decrease] {$-1/2$} (h);
  \draw[arc] (j) -- node[increase] {$+1/2$} (rightsink);
  \node[explain] at (0,-24) {sink};
  \node[explain] at (1,-24) {player};
  \node[explain] at (2,-24) {large item};
  \node[explain] at (3,-24) {player};
  \node[explain] at (4,-24) {same sink};
\end{tikzpicture}
\caption{An exchange at $k=1$. The two copies of $t$ are the same sink.
Arrows give the network directions. All four arcs initially carry $1/2$.
The displayed changes send player $i$ to large item $h$ and player $i'$
to the small-item option. Reversing every sign interchanges their roles.
The saturated arc from $h$ to $t$ lies outside the cycle.}
\label{fig:cycle}
\end{figure}

A simple cycle through $t$ contains exactly two incident arcs, both
entering $t$. In a reference direction, one gains flow and the other
loses flow. Write $a_\nu,b_\nu$ for these arc indices on cycle $\nu$
and $\sigma_\nu=1$ or $-1$ according to the chosen traversal.
Every other cycle can be oriented arbitrarily. Make two children,
one using these traversals and the other reversing all traversals.
Their average equals the parent on every arc. A zero arc remains zero.

Repeat separately for each flow down to level zero, dividing the
parent's weight equally between its two children. There are at most
$(|E|+1)2^K$ leaves, and $2^K\le4096\max\{1,r\}$. The leaves are
integral flows with mean $f$. In particular, for the choice network
they give the correct large-item marginals. It remains to choose the
directions so that \emph{both} children at each step satisfy the bounds
needed for Lemma~\ref{lem:service}.

\subsection{Computing a single allocation}\label{sec:single}

For a specified cost vector, the following algorithm keeps only one
path through the decomposition. To obtain the distribution in Theorem~\ref{thm:marginals}, we retain both children and use
Lemma~\ref{lem:complete} at every leaf.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\hrule height 0.6pt\smallskip
\noindent\textbf{Algorithm 1.} Rounding a feasible point of cost at most $B$
at target $T$.\par\smallskip\hrule height 0.3pt
\begin{enumerate}
\item Price $(i,h)$ at $c_{ih}$, $(h,t)$ at zero, and $(i,t)$ at
$\sum_j c_{ij}u_{ij}$. Take a minimum-cost integral flow in the
scaled box of Section~\ref{sec:grid} and divide it by $2^K$.
\item For $k=K,\ldots,1$, partition the odd arcs into cycles.
Choose directions using Section~\ref{sec:random} for $D=30.5$ or
Section~\ref{sec:det} for $D=48$. Keep the cheaper of the
two opposite updates.
\item Keep the large items specified by the integral flow. For
the remaining players compute shares by Lemma~\ref{lem:service}.
Assign items by a minimum-cost matching of the full slots,
pricing item $j$ at $c_{ij}$ for a slot of $i$.
\end{enumerate}
\hrule height 0.6pt
\end{minipage}\par\medskip
The input flow costs $C(x,z)$. Its scaled copy is feasible in step 1,
and the two costs in step 2 average to the parent cost. In step 3 the
fractional matching of the full slots costs at most the sum of the
prices of the selected direct arcs, since $y_{ij}\le u_{ij}$ and
costs are nonnegative. Integrality of the matching polytope gives
the same bound for the cheapest matching. Thus no step increases
the cost, and only $K$ rounds of choosing directions are needed.

\section{A randomized bound by partial resampling}\label{sec:random}

For a flow $g$ in the choice network, let $I(g)=\{i:\pi_i(g)>0\}$ and
define
\[
    M(g)=\max_{i\in I(g)}\ \sum_{\ell\in I(g)}\pi_\ell(g)\ov_{i\ell},
\]
with empty maximum zero. By \eqref{eq:initial} and \eqref{eq:griderr},
$M(g^{(K)})\le513/512$. At a leaf $M$ is the largest row sum of
$\Gamma_R$. The following lemma gives the discrepancy estimate used
to pass from one level to the next. We include the constants because
the asymptotic order alone conceals a substantial loss in this application.

\subsection{A signing lemma by sampling without replacement}

For an integer $h\ge2$, let $B_h$ be the piecewise linear interpolation
on $[0,\infty)$ of the numbers $\binom{j}{h}$ at integers $j\ge0$.
Thus for $j=\floor t$,
\[
    B_h(t)=\binom{j}{h}+(t-j)\binom{j}{h-1},
\]
where $\binom{j}{s}=0$ if $j<s$. The slopes $\binom{j}{h-1}$
are nonnegative and nondecreasing, so $B_h$ is nondecreasing and convex.

\begin{lemma}[Signing with bounded row and column sums]\label{lem:scalar}
Let $L,h$ be integers with $2\le h\le L$. Let $Y$ be a rational
matrix with entries in $[-1,1]$, absolute row sums at most $L$, and
absolute column sums at most $2L$. Suppose $0\le b\le L$ is rational,
$t=(L+b)/2\ge h$, and
\begin{equation}\label{eq:scalar}
    (2h-1)^2\left(\frac{h}{2(h-1)}\right)^h\binom{L}{h}
                    \ \le\ B_h(t).
\end{equation}
A Las Vegas algorithm finds signs $\sigma$ with
$\norm{Y\sigma}_\infty\le b$ in expected time polynomial in $L$
and the input bit length.
\end{lemma}

\begin{proof}
We use the following sufficient form of the partial resampling theorem
of Harris and Srinivasan~\cite[Definitions~2.1 and 3.7, Algorithm~2,
Theorem~3.8 and (10), full version]{HS}. Each variable takes one of
finitely many values. An atom specifies one variable and its value.
A consistent set of atoms uses each variable at most once. We use
one family $A$ of complete assignments for each bad event. Choose
weights $Q_A(F)\in[0,1]$ on nonempty consistent sets. For each
realization of $A$, the weights of the sets contained in
that realization must sum to at least one. Given positive atom weights
$\lambda_{\nu,s}$, let $\lambda_\nu=\sum_s\lambda_{\nu,s}$,
$\lambda^F=\prod_{(\nu,s)\in F}\lambda_{\nu,s}$ and define
\[
  S_A=\sum_F Q_A(F)\lambda^F,\qquad
  G_{\nu A}=\sum_{F\ \text{using }\nu} Q_A(F)\lambda^F .
\]
The quantity subtracted from one in the denominator of
\cite[Theorem~3.8]{HS} is a maximum of sums over neighbors within
a family. Each such sum is bounded by the full nonnegative sum $S_A$.
The numerator $G_{\nu A}$ includes sets using any value of $\nu$.
It therefore suffices that
\begin{equation}\label{eq:HS}
   S_A<1,\qquad
   \sum_A\frac{G_{\nu A}}{1-S_A}\le\lambda_\nu-1
        \quad\text{for every variable }\nu.
\end{equation}
Start with independent variables having probabilities
$\lambda_{\nu,s}/\lambda_\nu$. Choose any violated family. For its
current realization, select a contained set $F$ with probability
proportional to $Q_A(F)$ and redraw its variables independently from
their original laws. The expected number of resampling steps is at
most $\sum_\nu(\lambda_\nu-1)$.

Use one fair sign per column. Each row gives two bad events, one for
each direction, in which the signed sum in that direction exceeds
$b$. Fix a row and a direction. Give weight $a_\nu=|Y_{i\nu}|$ to
the atom that makes entry $\nu$ positive in this direction, omitting
zeros. Write $W=\sum_\nu a_\nu$. We bring the total atom weight up to
the integer $L$ without changing the event. Split $L-W$ into pieces
of size at most one, using at most $L$ pieces. For each piece of size
$c$ introduce a private fair sign and give both of its atoms weight
$c/2$. Use the same private signs for both directions of this row.
In every assignment exactly one atom of each private sign is true.
Consequently, writing $A$ for the event and $s$ for the directed row
sum, the total weight of the true atoms is
\begin{equation}\label{eq:padding}
              (W+s)/2+(L-W)/2=(L+s)/2 .
\end{equation}
Here $A$ is one family containing all complete assignments with
$s>b$, including all choices of the private signs. At any time there
is only one true complete assignment, even if several families contain it.

Let $q$ be the resulting vector of atom weights. Since $0\le q\le1$
and $\sum_e q_e=L$, we can form a polynomial-size list of sets $U$
of exactly $L$ atoms with inclusion probabilities $q_e$. Indeed, apply
Lemma~\ref{lem:box} to parallel unit arcs carrying $q_e$ between two
nodes with balances $L$ and $-L$. This is an auxiliary distribution,
fixed before the sign assignment is drawn. A set $U$ may contain
both atoms of a private sign. We require only its fixed cardinality
and the inclusion probabilities, with no independence assumption.

For each \emph{consistent} set $F$ of $h$ atoms, define
\begin{equation}\label{eq:hit}
                Q_A(F)=\Pr_U[F\subseteq U]/B_h(t),
\end{equation}
and put $Q_A(F)=0$ otherwise. These weights are at most one since
$t\ge h$. Fix a realization of $A$ and let $Z$ be the set of all
true atoms. The set $U\cap Z$ is always consistent, and
$\E_U|U\cap Z|>t$ by~\eqref{eq:padding}. Convexity gives
\[
 \sum_{F\subseteq Z} Q_A(F)
    =\frac{\E_U\binom{|U\cap Z|}{h}}{B_h(t)}
    \ge\frac{B_h(\E_U|U\cap Z|)}{B_h(t)}\ge1 .
\]
This verifies the hitting property even for fractional entries.
The fixed size of $U$ lets us count subsets without replacement.

Set $\lambda_{\nu,+}=\lambda_{\nu,-}=\lambda=h/(2(h-1))$ for all
signs. For a variable $\nu$ let $a_{\nu A}$ be the combined weight
of its two atoms in this row and direction. Counting all $h$-subsets
of $U$, including any inconsistent ones for an upper bound, gives
\begin{equation}\label{eq:SW}
 S_A\le H:=\lambda^h\binom{L}{h}/B_h(t),\qquad
 G_{\nu A}\le a_{\nu A}\,\frac{h}{L}H.
\end{equation}
Indeed, each included atom belongs to $\binom{L-1}{h-1}$ subsets.
If both atoms of a private sign occur, counting them separately only
increases the upper bound.
For a column sign $\sum_A a_{\nu A}\le4L$ by the column bound and
the two directions. For a private sign this sum is at most two.
As $H\le(2h-1)^{-2}$ by~\eqref{eq:scalar}, we obtain
\[
  \sum_A\frac{G_{\nu A}}{1-S_A}
      \le \frac{4hH}{1-H}\le\frac1{h-1}=2\lambda-1 .
\]
Thus~\eqref{eq:HS} holds.

To resample a violation with true atoms $Z$, pick a list member $U$
with probability proportional to its list weight times
$\binom{|U\cap Z|}{h}$, then pick a uniform $h$-subset of $U\cap Z$.
For a fixed true $F$ this gives probability
\[
   \frac{\sum_{U\supseteq F}\Pr(U)}
        {\sum_U\Pr(U)\binom{|U\cap Z|}{h}}
      = \frac{Q_A(F)}{\sum_{F'\subseteq Z}Q_A(F')}.
\]
In particular, the law used to pick $U$ during a resampling differs
in general from the auxiliary law used to define the weights.
There is no need to list all realizations or all $h$-sets.
All binomial coefficients have $O(L)$ bits and
Lemma~\ref{lem:box} bounds the bit lengths of the list weights.
Exact discrete sampling from rational weights uses an expected
polynomial number of fair bits, for instance by rejection from a
power-of-two range after clearing denominators. The expected number
of resamplings is at most the number of signs divided by $h-1$.
Discard the private signs at termination.
\end{proof}

\subsection{The changing set of constraints}

Suppose $g=g^{(k)}$, $M(g)\le M_k$, and $\delta=2^{-k}$. Form one
row per $i\in I(g)$ and one column per cycle through $t$. Write
$\ov_{i,a}$ for $\ov_{i\ell}$ if the arc $a$ is $(\ell,t)$ and zero
for other arcs. Set
\[
          Y_{i\nu}=\ov_{i,a_\nu}-\ov_{i,b_\nu},
          \qquad W_k=2^k M_k .
\]
All entries belong to $[-1,1]$. Write $m_i=\pi_i(g)/\delta$ for
$i\in I(g)$. These are positive integers. Each odd direct arc carries
at least $\delta$ and occurs in exactly one column. Thus
$\sum_\nu|Y_{i\nu}|\le W_k$. For any direct arc $(\ell,t)$ in a column,
$\ell$ belongs to $I(g)$ and symmetry gives
\[
  \sum_{i\in I(g)} m_i\ov_{i\ell}
    =\delta^{-1}\sum_{i\in I(g)}\pi_i(g)\ov_{\ell i}\le W_k .
\]
Consequently
\begin{equation}\label{eq:weightedcol}
                \sum_i m_i|Y_{i\nu}|\le 2W_k .
\end{equation}
Restricting the rows to $I(g)$ is essential for the unweighted column
bound that follows from $m_i\ge1$.

Index the two children by $d\in\{1,-1\}$. Row $i$ changes by
$d\delta(Y\sigma)_i$. The load bound in a child concerns only the
rows still active there. If $m_i\ge2$, player $i$ remains active in
both children. If $m_i=1$, the direct arc is odd. Its unique cycle
$c(i)$ determines which child keeps the row. Put $\eta_i=1$ if the
arc is $a_{c(i)}$ and $\eta_i=-1$ if it is $b_{c(i)}$. Then the
child indexed by $d$ keeps row $i$ exactly when
$\sigma_{c(i)}=d\eta_i$. At most two rows have the same controlling
column $c(i)$.

It suffices to enforce $d(Y\sigma)_i\le e_k$ whenever child $d$
keeps row $i$. Since a zero direct arc stays zero, this gives the
common bound for both children
\begin{equation}\label{eq:scalarrec}
                         M_{k-1}=M_k+2^{-k}e_k .
\end{equation}
The next lemma exploits the difference between the two kinds of rows.
For a row present in just one child, every resampling will include
the sign that determines this child. Rows present in both children
can afford a larger resampling weight because they count at least
twice in~\eqref{eq:weightedcol}.

\begin{lemma}\label{lem:control}
Let $W=W_k>1$ and $1\le e\le W$ be rational. For integers
$2\le h\le L$, put
\[
 \alpha=\min\{1,L/(W-1)\},\qquad t=\frac{L+\alpha(e-1)}{2},
 \qquad \lambda=\frac{h+1}{2h}.
\]
Suppose $t\ge h$ and
\begin{equation}\label{eq:control}
 (1+h C)\lambda H\le1,\qquad
 C=4\left(1+\frac{W\alpha h}{L}\right),\qquad
 H=\frac{\lambda^h\binom Lh}{B_h(t)} .
\end{equation}
A Las Vegas algorithm enforces all the required inequalities with
$e_k=e$ in expected time polynomial in $L$ and the input bit length.
\end{lemma}

\begin{proof}
For each $(i,d)$ use a single family of complete assignments for which
child $d$ keeps row $i$ and $d(Y\sigma)_i>e$. We build the hitting
sets of Lemma~\ref{lem:scalar} on a modified row.

If $m_i=1$, omit entry $c(i)$ and put $a=|Y_{i,c(i)}|$. Otherwise
keep all entries and put $a=0$. Multiply the remaining entries by
$\alpha_i=\min\{1,L/(W-a)\}\le\alpha$. Their absolute sum is at most
$L$. In a violating assignment the directed sum on this scaled row
exceeds
\[
              \alpha_i(e-a)\ \ge\ \alpha(e-1).
\]
Indeed, both $e-a$ and $L(e-a)/(W-a)$ are nonincreasing in $a$ on
$[0,1]$. Pad the scaled row as in~\eqref{eq:padding} and form the
weights~\eqref{eq:hit} with the stated $t$. The same convexity argument
gives total weight at least one on true sets.

For $m_i=1$ adjoin the atom $(c(i),d\eta_i)$ to each $h$-set of
positive weight, transferring its weight to the enlarged set. This atom is true throughout the family and its
variable does not occur in the modified row or the padding. This
injection therefore preserves consistency and the hitting property.
For $m_i\ge2$ keep the $h$-sets unchanged.

Give each atom weight $\lambda$ in~\eqref{eq:HS}. For a family $A$
the bound on $S_A$ is $\lambda H$ if $m_i=1$ and $H$ otherwise.
Write $R=\lambda H/(1-\lambda H)$. Since $C\ge4$,
\eqref{eq:control} gives $H\le 2/(h+1)<1$, and hence
\[
      \frac{H}{1-H}\le 2R
      \qquad\text{and}\qquad C R\le 1/h .
\]
The first inequality follows from $\lambda H\le 2\lambda-1$.
For each remaining column $\nu$, counting as in~\eqref{eq:SW} gives
\[
       \frac{G_{\nu A}}{1-S_A}
          \le m_i\alpha|Y_{i\nu}|\,\frac hL R .
\]
Summing over rows and both directions costs at most
$4W\alpha(h/L)R$ per column by~\eqref{eq:weightedcol}. A column also
serves as the adjoined variable in at most four families, each
contributing at most $R$. A private variable occurs in at most two
families, each contributing at most $2(h/L)R$. Thus the total for
every variable is at most $CR\le 1/h=2\lambda-1$.

This proves~\eqref{eq:HS}. For $m_i=1$ sample the residual subset
as in Lemma~\ref{lem:scalar} and resample the controlling sign along
with that subset. The operation uses the prescribed law since the
adjoined atom is fixed within the family. The expected number of
steps is at most the number of signs divided by $h$.
\end{proof}

\subsection{The constant in the randomized guarantee}

For $k\ge22$ use Lemma~\ref{lem:scalar} with
\[
  L=\ceil{1.016\cdot 2^k},\qquad
  h=\ceil{1.6\sqrt{k2^k}},\qquad e_k=b=h .
\]
Starting with $513/512$, all the increments from these levels give
\[
 \frac{513}{512}+\sum_{k\ge22}2^{-k}h
 \le \frac{513}{512}
   +1.6\,\frac{11}{3}\sqrt{\frac{22}{2^{22}}}+2^{-21}<1.016 .
\]
The ratio of consecutive terms $\sqrt{k/2^k}$ is at most $8/11$.
This proves inductively that $W_k\le L$, as required.

We verify~\eqref{eq:scalar}. For $t\ge h$ we have
$B_h(t)\ge \prod_{s=0}^{h-1}(t-s)/h!$ since the polynomial on the
right is convex on $[h-1,\infty)$, as seen by expanding it in
$t-h+1$. Here $h\le2\sqrt{k2^k}$ and $L+h\le1.06\cdot 2^k$.
In particular $h\le L$. Using natural logarithms,
\begin{align*}
 \log\frac{2^h B_h((L+h)/2)}{\binom Lh}
 &\ge \sum_{s=0}^{h-1}\log\!\left(1+\frac{h-s}{L-s}\right)\\
 &\ge \frac{h(h+1)}{2(L+h)}\ge 1.2k .
\end{align*}
The second inequality uses $\log(1+x)\ge x/(1+x)$ for $x\ge0$.
On the other side,
\[
 2\log(2h-1)+h\log\!\left(\frac h{h-1}\right)
       \le \log(16k)+k\log 2+2 < 1.2k .
\]
The last bound holds at $k=22$ using $\log 2<0.7$, and the derivative
of the middle expression is smaller than $1.2$ thereafter.

\begin{table}[htbp]
\centering
\caption{Parameters for Lemma~\ref{lem:control}. Start at $M_{21}=1.016$ and use~\eqref{eq:scalarrec} in decreasing order of $k$. All decimals are exact.}
\label{tab:scalar}
\smallskip
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrrr@{}}
\toprule
$k$ &21&20&19&18&17&16&15\\
$L$ &2130705&1069957&538180&271317&137209&69684&35594\\
$h$ &8721&6053&4201&2916&2026&1409&981\\
$e_k$ &9208.402&6405.014&4455.609&3100.724&2159.512&1505.972&1052.366\\
\midrule
$k$ &14&13&12&11&10&9&8\\
$L$ &18323&9529&5024&2695&1478&833&485\\
$h$ &686&481&340&242&174&127&94\\
$e_k$ &737.629&519.276&367.740&262.567&189.465&138.542&102.950\\
\midrule
$k$ &7&6&5&4&3&2&1\\
$L$ &294&185&122&85&61&46&36\\
$h$ &71&55&44&36&30&25&22\\
$e_k$ &77.957&60.382&47.771&38.755&32.243&27.373&23.671\\
\bottomrule
\end{tabular*}
\end{table}

For the last 21 levels use Table~\ref{tab:scalar}. At each step set
$W=2^kM_k$, $e=e_k$ and compute $\alpha,t$ as in
Lemma~\ref{lem:control}. The entries satisfy $1\le e\le W$ and
$h\le t\le L$. To check~\eqref{eq:control}, put $j=\floor{t}$,
$t-j=u/v$ and $1+hC=w/z$ with positive denominators. The integer
comparison in each column is
\[
 vw(h+1)^{h+1}\binom Lh
 \le z(2h)^{h+1}\left(v\binom jh+u\binom j{h-1}\right).
\]
Summing~\eqref{eq:scalarrec} gives
\[
                  M_0=\frac{6391955661}{209715200}<30.5 .
\]
If $K<21$, start at column $K$ with the upper bound $M_K$ obtained
from the preceding columns, which already exceeds $513/512$. We use
the same convention in Section~\ref{sec:det}.

Lemmas~\ref{lem:service} and~\ref{lem:complete} give
Theorem~\ref{thm:marginals} for $D=30.5$. The integers $L$ are
polynomial in the network size since $2^K\le4096\max\{1,r\}$.
The ceilings at high levels can be computed by integer arithmetic.
There are polynomially many signing calls even for the full list.
Each has a uniform polynomial bound on its conditional expected time.

\section{A deterministic bound by the local lemma}\label{sec:det}

The same matrices admit a deterministic treatment. A direct application
of the algorithmic local lemma to whole rows has two difficulties. A
column may have many tiny entries, and an event on a long row may be
expensive to handle even if its probability is small. We group entries
of comparable magnitude and limit the number of signs in each event.
The probability allowed for an event will be proportional to the scale
of its entries.

\subsection{Signing blocks of coefficients}

We use Harris's deterministic local lemma~\cite[Theorem~3.7(2), full
version]{Harris}. Consider independent finite variables and a finite
collection of bad events $A$. Write $V(A)$ for the variables used by
$A$ and $p_A$ for its probability. A partial-expectations oracle
computes $p_A$ conditioned on any partial assignment. Given such an
oracle running in polynomial time, for fixed $0<\varepsilon<1$ it
suffices to find $\lambda>0$ such that
\begin{equation}\label{eq:harris}
    \sum_{A:\nu\in V(A)} p_A^{1-\varepsilon}
             (1+\lambda)^{|V(A)|}\le\lambda
             \qquad\text{for every variable }\nu .
\end{equation}
An assignment avoiding all events can then be found deterministically
in time polynomial in the numbers of variables and events, the alphabet
size, and $(1+\lambda)^{\max_A |V(A)|}$. We will bound this last
quantity explicitly.

\begin{lemma}\label{lem:blocks}
Let $Y$ be a rational matrix with entries in $[-1,1]$, absolute row
sums at most $W$ and absolute column sums at most $2W$, for rational
$W\ge1$. Write $\kappa=256/255$ and
\[
 P(W)=\frac{16}{15}\log(64W^2)+\frac{16}{225}\log16+\frac1{16},
 \qquad f_x(u)=\frac{\kappa}{W}+\log\cosh(xu).
\]
In time polynomial in $W$ and the input bit length, a deterministic
algorithm finds signs $\sigma$ that satisfy, for every real $x>0$,
\begin{equation}\label{eq:blockbound}
  \norm{Y\sigma}_\infty\le b(W,x):=\frac1{1024}
    +\frac{\kappa P(W)+ W\max\{f_x(1),16f_x(1/16)\}}{x}.
\end{equation}
\end{lemma}

\begin{proof}
Let $q$ be the number of columns. Take the smallest power $Q$ of $16$
with $Q\ge1024\max\{1,q\}$. Round each entry toward zero to a multiple
of $1/Q$, obtaining $\widehat Y$. This loses at most $1/1024$ in any
signed row sum. Consider independent fair column signs.

Within each row, group the nonzero rounded coefficients by magnitude.
Class $j\ge0$ consists of magnitudes in $(c_j/16,c_j]$, where
$c_j=16^{-j}$. Split each class into blocks of size
\[
    s=\ceil{256 W A_0},\qquad A_0=\ceil{\log_2(64W^2 Q)},
\]
allowing the last block to be shorter. For a block $C$ of size $m$ in
row $i$ and class $j$, write $S_C=\sum_{\nu\in C}\widehat Y_{i\nu}
\sigma_\nu$. Use the bad event $|S_C|>b_C$, where $b_C$ is the
smallest nonnegative multiple of $1/Q$ for which
\begin{equation}\label{eq:blocktest}
   \Pr(|S_C|>b_C)^{255/256}(1+1/W)^m\le\frac{c_j}{32 W^2}.
\end{equation}
Such a threshold exists since $|S_C|\le m$.

To implement the oracle, start with the fixed part of $QS_C$. For
each unfixed sign, add the counts for the two possible shifts in the
integer sum. All sums are in $[-qQ,qQ]$ and the counts have at most
$q+1$ bits. This gives the exact conditional probability by dividing
the count beyond the threshold by the number of completions.
The unconditional distribution also gives $b_C$ by scanning the grid
and raising both sides of~\eqref{eq:blocktest} to power $256$.
After preprocessing, each oracle query takes time polynomial in $q$.
One may pad the variable list with unused signs to cover the input
length. The ceiling in $A_0$ uses only comparisons to powers of two.

For $\varepsilon=1/256$ and $\lambda=1/W$, each block containing
variable $\nu$ contributes at most
$c_j/(32W^2)\le|\widehat Y_{i\nu}|/(2W^2)$
to~\eqref{eq:harris}. Each entry occurs in just one block, so the
column bound gives~\eqref{eq:harris}. There are at most as many
events as entries. Moreover,
\[
       (1+1/W)^s\le \exp(256A_0+1),
\]
which is polynomial in $W$ and $Q$. Harris's algorithm therefore
finds signs satisfying all block thresholds. If there are no blocks,
any signs suffice.

For clarity, the bit complexity of the search is polynomial as well.
In the proof of~\cite[Theorems~3.4 and 3.7]{Harris} we need only
avoid bad events, with no auxiliary objectives. The enumeration uses
dyadic cutoffs. The conditional expectation counts compatible
witness graphs in the low-weight family, using sums of products of
oracle probabilities. There are polynomially many graphs of polynomial
size, and the probabilities are dyadic with at most $q$ fractional
bits. All comparisons can thus be made with polynomial bit length.

We now estimate the sum of the thresholds in a row. Put
$u_\nu=|\widehat Y_{i\nu}|/c_j$ for $\nu\in C$. The exponential
moment bound at $x/c_j$ gives
\[
 \Pr(|S_C|>b)\le 2\exp(-xb/c_j)\prod_{\nu\in C}\cosh(xu_\nu).
\]
Using $\log(1+1/W)\le1/W$ and $\kappa\ge1$, we obtain
\begin{equation}\label{eq:blockcost}
 b_C \le \frac{c_j}{x}
   \left(\kappa\log(64W^2/c_j)+\sum_{\nu\in C}f_x(u_\nu)\right).
\end{equation}
Indeed, the right side as a real threshold meets~\eqref{eq:blocktest}.
Rounding it down to the grid leaves the strict exceedance event
unchanged. This argument holds for every $x>0$ with the same $b_C$.

Put $F_x=\max\{f_x(1),16f_x(1/16)\}$. The line $uF_x$ dominates
$f_x(u)$ at both endpoints of $[1/16,1]$, hence throughout this
interval by convexity. Summing $c_j f_x(u_\nu)$ over all entries of
a row therefore costs at most $W F_x$.

Allowing one block in each class costs
\[
  \sum_{j\ge0} c_j\log(64W^2/c_j)
       =\frac{16}{15}\log(64W^2)+\frac{16}{225}\log16
\]
before the factor $\kappa/x$. If a class has $m_j$ entries there
are at most $m_j/s$ additional blocks. Each occupied class satisfies
$c_j\ge1/Q$, so $\log(64W^2/c_j)\le A_0$. The extra cost is at most
\[
    \frac{A_0}{s}\sum_j c_j m_j \le \frac{16W A_0}{s}\le\frac1{16}.
\]
Adding the rounding error proves~\eqref{eq:blockbound}.
\end{proof}

\subsection{The deterministic guarantee}

At level $k$ use Lemma~\ref{lem:blocks} with $W=2^k M_k$, justified
by~\eqref{eq:weightedcol}. This time we bound both directions for
every active row. For $k\ge22$ take $x=2\sqrt{k/2^k}$ in the analysis.
As long as $M_k\le1.02$, the bound $\log\cosh y\le y^2/2$ gives
\[
  W\max\{f_x(1),16 f_x(1/16)\}
     \le\max\{\kappa+2.04k,16\kappa+0.1275k\}=\kappa+2.04k .
\]
Also $\kappa(P(W)+1)\le1.84k$, by substituting $W\le2^{k+1}$ and
$\log 2<0.7$ and comparing the resulting affine functions at $22$
and their slopes. Hence $b(W,x)\le2\sqrt{k2^k}$. Induction using
\eqref{eq:scalarrec} is justified by
\[
    \frac{513}{512}+\sum_{k\ge22}2\sqrt{k/2^k}
    \le\frac{513}{512}+2\cdot\frac{11}{3}\sqrt{\frac{22}{2^{22}}}<1.02 .
\]

\begin{table}[htbp]
\centering
\caption{Deterministic bounds. Start at $M_{21}=1.02$ and use~\eqref{eq:scalarrec} in decreasing order of $k$. All decimals are exact.}
\label{tab:blocks}
\smallskip
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrrr@{}}
\toprule
$k$ &21&20&19&18&17&16&15\\
$x$ &0.006&0.008&0.011&0.015&0.021&0.029&0.039\\
$e_k$ &12573.14&8736.22&6073.08&4225.31&2941.71&2052.62&1436.40\\
\midrule
$k$ &14&13&12&11&10&9&8\\
$x$ &0.053&0.071&0.095&0.125&0.163&0.209&0.263\\
$e_k$ &1009.27&713.24&507.94&365.41&266.26&197.09&148.61\\
\midrule
$k$ &7&6&5&4&3&2&1\\
$x$ &0.326&0.397&0.475&0.557&0.643&0.728&0.811\\
$e_k$ &114.43&90.15&72.73&60.10&50.83&43.94&38.77\\
\bottomrule
\end{tabular*}
\end{table}

For the remaining levels Table~\ref{tab:blocks} gives $e_k\ge b(W,x)$.
We detail rational upper bounds to make these comparisons reproducible.
For $0\le y\le1$ use
\[
             \log\cosh y\le y^2/2-y^4/12+y^6/45 .
\]
Indeed, $\tanh y\le y$ and $(\tanh y)'=1-\tanh^2 y$ imply
$\tanh y\ge y-y^3/3$. Substitute this lower bound back in the
derivative and integrate twice, dropping the final negative term.
For logarithms, write the argument as $2^d z$ with integer $d\ge0$,
$1\le z\le2$. Use $u=(z-1)/(z+1)$ and sum the tail of the series geometrically.
For both $z$ and $2$ we use
\[
 \log z\le 2\left(\sum_{i=0}^{11}\frac{u^{2i+1}}{2i+1}
                   +\frac{u^{25}}{25(1-u^2)}\right).
\]
With these substitutions the slack in every column exceeds $0.005$.
The resulting bound is
\[
                     M_0=\frac{5021796707}{104857600}<48 .
\]
Since $W\le 48\cdot 2^K$ is polynomially bounded, this proves the
deterministic part of Theorem~\ref{thm:marginals} for $D=48$ by
Lemmas~\ref{lem:service} and~\ref{lem:complete}. The polynomial
degree in this use of the deterministic local lemma can be large.
The proof of Theorem~\ref{thm:main} is now complete.

\section{Spectral rounding by matrix signing}\label{sec:spectral}

We now turn to vector labels. For player-dependent values the row
and column estimates used above need no longer hold simultaneously.
An operator norm bound will replace them. The following argument uses
the matrix signing result of~\cite{JSS}. It applies to arbitrary flow
networks because it uses only the location of the monitored arcs. For each arc $e$ let $v_e\in\Q^d$ have Euclidean
norm at most one, with $v_e=0$ except on the monitored arcs entering
$t$. Define
\[
                    G(g)=\sum_{e\in E}g_e v_e v_e^\top .
\]
We use $\preceq$ for the positive semidefinite order.

\begin{theorem}[Spectral rounding at a sink]\label{thm:flow}
In the network of Section~\ref{sec:network}, let $G(f)\preceq I_d$.
One can deterministically compute in polynomial time a polynomial-size
distribution on integral flows with mean $f$ such that every member
$F$ satisfies
\[
                        G(F)\preceq 104.475\,I_d .
\]
The algorithm uses the positive semidefinite signing theorem
of Jadbabaie, Saberi, and Sra~\cite[Theorem~1.1]{JSS}.
\end{theorem}

\subsection{Reorienting a pair before the next signing}\label{sec:pair}

The external theorem, specialized to a zero fractional start, finds
signs for rational symmetric positive semidefinite matrices $H_\nu$
of the same dimension. In deterministic polynomial
time it guarantees
\begin{equation}\label{eq:JSS}
    \norm{\sum_\nu\sigma_\nu H_\nu}
        \le3.37\sqrt{\norm{\sum_\nu\tr(H_\nu)H_\nu}} .
\end{equation}
An empty list or a list of zero matrices requires no call.

At level $k$ put $\delta=2^{-k}$. For the arcs on cycles through $t$
let
\[
   A_\nu=v_{a_\nu}v_{a_\nu}^\top,\qquad
   B_\nu=v_{b_\nu}v_{b_\nu}^\top,\qquad
   P=\delta\sum_\nu(A_\nu+B_\nu).
\]
The arcs in this sum are distinct and carry at least $\delta$ each.
Consequently $P\preceq G(g^{(k)})$. The two children change the
matrix by opposite quantities
\begin{equation}\label{eq:change}
             \pm\delta\sum_\nu\sigma_\nu(A_\nu-B_\nu).
\end{equation}
To sign the differences, we may first interchange the two members
of any pair. Doing so changes the reference traversal only.

\begin{lemma}\label{lem:refine}
Suppose $\norm{G(g^{(k)})}\le M$.
Let $v$ bound the norm of the difference
$\delta\sum_\nu(A_\nu-B_\nu)$ for the current ordering. One application
of \eqref{eq:JSS} gives an ordering for which the norm is at most
\begin{equation}\label{eq:improve}
                    v'=6.74\sqrt{\delta(M+v)} .
\end{equation}
\end{lemma}
\begin{proof}
Set $X=\delta\sum_\nu A_\nu$ and $Y=\delta\sum_\nu B_\nu$ in the
current ordering. Since $X+Y=P$ and $\norm{X-Y}\le v$,
both $X$ and $Y$ are at most $(M+v)I_d/2$ in semidefinite order.
Apply \eqref{eq:JSS} to $H_\nu=\diag(A_\nu,B_\nu)$.
Their traces are at most two, so
\[
    \norm{\sum_\nu\tr(H_\nu)H_\nu}
            \le 2\max\{\norm X,\norm Y\}/\delta
            \le (M+v)/\delta .
\]
Interchange the members of each pair whose sign is negative.
The new difference is $\delta$ times the difference of the two
principal blocks of the signed sum. Its norm is at most twice
$\delta$ times the right-hand side of \eqref{eq:JSS}, as claimed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:flow}]
At each level start with any ordering. The initial difference has
norm at most $M$, since $-P\preceq X-Y\preceq P$. For a current
upper bound $M\ge1$ set
\begin{equation}\label{eq:matrixrec}
 v_0=M,\qquad v_{s+1}=6.74\sqrt{\delta(M+v_s)} .
\end{equation}
Apply Lemma~\ref{lem:refine} twice if $k\ge11$ and four times
otherwise. Only the last ordering determines the orientations for
the actual flow update. The intermediate signings leave the flow
unchanged. By \eqref{eq:change}, both children have norm at most
$M+v_s$ after $s$ signings.

By \eqref{eq:griderr} the initial norm is at most $513/512$.
We have $v_1\le9.54\sqrt{\delta M}$ and
\[
 v_2\le6.74\sqrt{\delta M}
            \left(1+4.77\sqrt{\delta/M}\right).
\]
Using $\sqrt{M+v_2}\le\sqrt M+v_2/(2\sqrt M)$ bounds the increase
in the square root by $3.37(\sqrt\delta+4.77\delta)$.
Summing for $k\ge11$, the square root at level 10 is at most
\[
     \sqrt{513/512}+
       3.37\left(\frac{1+\sqrt2}{32}+\frac{4.77}{1024}\right)
          <\sqrt{13/8}.
\]
The last inequality follows by substituting $1.001$ and $1.415$
as upper bounds on the first two radicals.

\begin{table}[htbp]
\centering
\caption{Bounds on the operator norm after four signings per level.
Each application of \eqref{eq:matrixrec} rounds $v_{s+1}$ up to
the next multiple of $0.001$, including equality.}
\label{tab:matrix}
\smallskip
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
Level &10&9&8&7&6&5\\
Bound &1.625&1.917&2.377&3.122&4.368&6.521\\
\midrule
Level &5&4&3&2&1&0\\
Bound &6.521&10.359&17.390&30.573&55.745&104.475\\
\bottomrule
\end{tabular*}
\end{table}

Table~\ref{tab:matrix} bounds the last ten updates $M\gets M+v_4$.
Each entry can be checked by squaring nonnegative rationals.
The rounded bounds suffice because the recurrence is increasing
in both arguments. This gives the claimed norm at every leaf.
The signings involve only the original rational vector coordinates
and the ordering of the pairs. No evaluation of an eigenvalue
or a radical is required by the algorithm. The support and bit
bounds follow from Section~\ref{sec:network}.
\end{proof}

\subsection{From vectors to requests}\label{sec:vectors}

For common values, the ideal vector for player $i$ has coordinates
$a_{ij}=\sqrt{d_j}\,u_{ij}$ indexed by small items. If there are no small items we may add one
zero coordinate. The squared norm
is at most $\sum_jd_ju_{ij}\le1$. For any real vector $w$,
Cauchy--Schwarz and \eqref{eq:requests} give
\begin{equation}\label{eq:embed}
 \sum_i p_i(a_i^\top w)^2
   \le\sum_i p_i\left(\sum_j d_j u_{ij}\right)
                  \left(\sum_j u_{ij}w_j^2\right)
   \le\norm w_2^2.
\end{equation}
Thus labeling the direct arcs by $a_i$ gives the required fractional
matrix bound. At a leaf, the selected vectors as columns of a matrix
$A$ give $G(F)=AA^\top$ and $\Gamma_R=A^\top A$, so the two norms
are equal.

For the algorithm, put $\theta=9999/10000$. Replace each square root
by a rational number between $\theta\sqrt{d_j}$ and $\sqrt{d_j}$.
For example, find an integer $s$ with
$2^{2s}\le d_j<2^{2s+2}$ and round the square root down to a multiple
of $2^{s-14}$ using integer comparisons. The bit lengths are polynomial.
The resulting labels $\widehat a_i$ satisfy \eqref{eq:embed} by
the same proof with the smaller values. At any leaf
$0\le\theta A\le\widehat A$ entrywise. For nonnegative matrices this
implies $\theta\norm A\le\norm{\widehat A}$, by taking coordinatewise
absolute values of test vectors. Theorem~\ref{thm:flow} therefore gives
\[
                  \norm{\Gamma_R}\le104.475/\theta^2<104.5.
\]
Thus Lemmas~\ref{lem:service} and~\ref{lem:complete} also give the
marginal guarantee~\eqref{eq:marg} for $D=104.5$. The reason to use
this weaker bound is its extension in Section~\ref{sec:hetero}.

\paragraph{An alternative signing input.}
For completeness, the rank-one signing theorem of Ezeunala and
Jiang~\cite[Theorem~1.1]{EJ} also gives a deterministic constant.
Stack $v_{a_\nu}$ and $v_{b_\nu}$ into one column $w_\nu$ and put
$H_\nu=w_\nu w_\nu^\top$. Then
$H_\nu^2\preceq2H_\nu\preceq4\diag(A_\nu,B_\nu)$.
Their bound $13\sqrt{\norm{\sum_\nu H_\nu^2}}$ on the signed sum,
followed by subtraction of the two principal blocks, bounds
\eqref{eq:change} by $52\sqrt{\delta M}$. Hence the final square
root is at most $\sqrt{513/512}+26(1+\sqrt2)<64\theta$.
This gives $D=4096$ and factor $8192$ without using \eqref{eq:JSS}.

\section{An existence bound for spectral rounding}\label{sec:exist}

The randomized algorithm already gives a smaller factor for common
values than the one we derive here. The advantage of the following
bound is that it applies to arbitrary vector labels at a sink. In
particular it does not require the row and column estimates of
Section~\ref{sec:random}.

\begin{theorem}\label{thm:exist}
Under the hypotheses of Theorem~\ref{thm:flow}, allowing real vector
labels, there exists a polynomial-size distribution on integral flows
with mean $f$ such that $G(F)\preceq32 I_d$ for every member $F$.
\end{theorem}

\begin{proof}
We use a rank-sensitive extension of the interlacing bound of Marcus,
Spielman, and Srivastava~\cite[Theorem~1.4]{MSS}. The result of Xu,
Xu, and Zhu~\cite[Theorem~1.4, preprint version]{XXZ} applies to
independent positive semidefinite random matrices $W_\nu$ of finite
support. We use it when each $\E W_\nu$ has rank at most four and
trace at most $\eta$. If $P\succeq0$ is fixed,
$P+\sum_\nu\E W_\nu\preceq M I$, and $0<\eta/M\le9/4$, some outcome
satisfies
\begin{equation}\label{eq:mss}
 \norm{P+\sum_\nu W_\nu}
       \le \left(\sqrt{M-\eta/3}+\sqrt{\eta}\right)^2 .
\end{equation}
Indeed, split $P$ and the positive semidefinite slack into deterministic
rank-one terms of trace at most $\eta$. Adjoin them to the list and
divide all matrices by $M$. The expectations now sum to the identity.
Use the cited theorem with rank parameter four and
$\varepsilon=\eta/M$, rescale and drop the slack.

Use the grid and the pairs of Section~\ref{sec:pair}. At level $k$,
let $M_k\ge1$ be a common upper bound on the norms of the current
matrices. We may start with $M_K=513/512$. Put $\delta=2^{-k}$ and
\[
      C=G(g^{(k)})-\delta\sum_\nu(A_\nu+B_\nu)\succeq 0 .
\]
The term $C$ is common to both children. Choose independently for
each cycle, with equal probabilities,
\[
 W_\nu=2\delta\,\diag(A_\nu,B_\nu)
       \quad\text{or}\quad
 W_\nu=2\delta\,\diag(B_\nu,A_\nu) .
\]
The diagonal blocks of $P+\sum_\nu W_\nu$, for $P=\diag(C,C)$, are
exactly the two child matrices. Each expectation has two identical
blocks $\delta(A_\nu+B_\nu)$, hence rank at most four in total and
trace at most $4\delta$. Also
\[
   P+\sum_\nu\E W_\nu=\diag(G(g^{(k)}),G(g^{(k)}))\preceq M_k I_{2d}.
\]
With $\eta=4\delta$ we have $\eta/M_k\le 2$. Thus one ordering gives
both children the bound~\eqref{eq:mss}. Keep them with equal weights.

For $k\ge5$ we may use the weaker update
$\sqrt{M_{k-1}}=\sqrt{M_k}+2\sqrt\delta$. Summing gives
\[
 \sqrt{M_4}\le\sqrt{513/512}+(1+\sqrt2)/2<2.209 .
\]
For $k=4,3,2,1$ use upper bounds $r_k$ on the square roots, with
\[
 (r_4,r_3,r_2,r_1,r_0)=(2.209,2.691,3.367,4.318,5.655).
\]
Direct squaring verifies
$r_{k-1}\ge\sqrt{r_k^2-4\delta/3}+2\sqrt\delta$ at each step.
Finally $5.655^2<32$. The distribution has the support bound of
Section~\ref{sec:network} and rational weights, since choosing
orientations changes neither the grid nor the splitting probabilities.
\end{proof}

For $D=32$, apply Theorem~\ref{thm:exist} with the ideal labels in
Section~\ref{sec:vectors} and then Lemmas~\ref{lem:service}
and~\ref{lem:complete}. This gives the marginal
guarantee~\eqref{eq:marg} as well. The argument gives no polynomial-time
method to choose the matrix outcomes. Its consequence for
player-dependent values is described next.

\section{Player-dependent values}\label{sec:hetero}
\subsection{Separating the two roles}

The common value $d_j$ in the cut proof converts a flow of value into
a share of item $j$. If the normalized value is instead $d_{ij}$,
the conversion depends on the incoming edge. A dual argument gives the
same guarantee whenever the large and small options use disjoint item
sets. In particular, the ratios between positive small values of a
single item can be arbitrarily large.

\begin{lemma}\label{lem:dual}
Let $u_{ij}\in[0,1]$ and $d_{ij}\ge0$ satisfy
$\sum_j d_{ij}u_{ij}=1$ for $i\in R$. Let $A$ have columns
$a_i=(\sqrt{d_{ij}}u_{ij})_j$, $i\in R$. If
$\norm{A}^2\le D$ and $D\ge2$, then there exist shares
$0\le y_{ij}\le u_{ij}$ with $\sum_i y_{ij}\le1$ and
$\sum_j d_{ij}y_{ij}=1/D$ for all $i\in R$.
\end{lemma}

\begin{proof}
The case $R=\varnothing$ is immediate. Maximize $\lambda$ subject
to the edge and item bounds and
$\sum_j d_{ij}y_{ij}\ge\lambda$ for all $i\in R$.
The dual has nonnegative player weights $w_i$ summing to one
and nonnegative item prices $\rho_j$. Eliminating the dual variables
for the edge upper bounds gives objective
\[
           P+U=\sum_j\rho_j+
                 \sum_{i,j}u_{ij}(w_i d_{ij}-\rho_j)_+ ,
\]
where $P$ and $U$ denote the first and second terms.
The identity $a=(a-b)_++\min\{a,b\}$ and
$\min\{a,b\}\le\sqrt{ab}$ for $a,b\ge0$ give
\[
  1=\sum_{i,j}u_{ij}w_i d_{ij}
    \le U+(\sqrt{\rho})^\top A\sqrt w
    \le U+\sqrt{DP}.
\]
The square roots are coordinatewise. Since $0\le U\le1$, we have
$P+U\ge (1-U)^2/D+U\ge1/D$.
Strong duality and row scaling prove the claim. For rational data
the shares can be obtained by solving the primal linear program.
\end{proof}

\begin{corollary}\label{cor:separate}
Let $v_{ij}$ be the value to player $i$ of item $j$. Omit zero-value
edges. For $\rho\in\{64,209\}$, call a target $T>0$ separated if, for
each item, all its remaining values are at least $T/\rho$ or all are
below $T/\rho$. At any such target, every rational point of the
corresponding relaxation admits a polynomial-support distribution
with the value and marginal guarantees of Theorem~\ref{thm:marginals}
at $D=\rho/2$. In particular, a point
of cost at most $B$ certifies value at least $T/\rho$ within budget.
For $\rho=209$ the construction is deterministic and polynomial, giving
a $209$-approximation whenever $\OPT>0$ is separated at this factor.
\end{corollary}
\begin{proof}
At a separated target set $D=\rho/2$ and replace
$d_j$ by $d_{ij}=v_{ij}/T$ in \eqref{eq:mass}. The necessity proof
is unchanged. Equation~\eqref{eq:embed} holds with $d_{ij}$ in the
first factor because that factor is at most one for each player.
The second factor still uses $u_{ij}$, and each column satisfies
$\sum_i p_i u_{ij}\le1$. For $\rho=64$, apply
Theorem~\ref{thm:exist} with the ideal vectors. For $\rho=209$, use
the coordinatewise rational approximation in Section~\ref{sec:vectors}
and Theorem~\ref{thm:flow}. In both cases, use Lemma~\ref{lem:dual}
and the slot and completion argument of Lemma~\ref{lem:complete},
sorting each row by the values for its player. This gives the same
marginal and cost guarantees.

For the algorithm with $\rho=209$, neither the partition nor the
optimum need be given. Clear the denominators of the values and
consider integer targets from one through $\sum_j\max_i v_{ij}$
in the resulting units.
The comparisons change at integers $209v_{ij}+1$. Partition the range
at these breakpoints and skip intervals with mixed roles. Within
each remaining interval feasibility is monotone as the target
decreases. Indeed, multiply each small-item share by the ratio
of the new target to the old one, leaving $p$ and $x$ fixed.
Binary search in each interval therefore finds its largest feasible
target, if one exists. The interval containing the optimum is tested
under the hypothesis. Round at the greatest feasible target found.
If none exists return the empty allocation, which also handles
zero optimum. Empty columns can be discarded before the search.
\end{proof}

\subsection{Items that can serve both roles}\label{sec:mixed}

At a threshold $\tau>0$ call an item \emph{mixed} if it has eligible
positive values both below $\tau$ and at least $\tau$. Using the two
roles as independent copies risks assigning the item twice. We give
two ways to eliminate this conflict while keeping the original budget.

\begin{corollary}\label{cor:mixed}
For player-dependent values and $\OPT>0$, the following guarantees
hold deterministically.
\begin{enumerate}
\item Given a bound $k$ on the number of mixed items at $\OPT/209$, a
$209$-approximation takes $2^k\operatorname{poly}(|I|)$ time, where
$|I|$ is the input bit length.
\item Fix an integer $0\le h\le n$ and put $\tau=\OPT/(209+h)$.
Suppose that in some optimal allocation the total value to each
player of her mixed items worth less than $\tau$ to her is at most
$h\tau$. Then a polynomial-time algorithm achieves factor $209+h$.
In particular, it suffices that each player receives at most $h$
such items.
\end{enumerate}
\end{corollary}

\begin{proof}
In the first case, use the target intervals from
Corollary~\ref{cor:separate}, skipping only those with more than $k$
mixed items. For each of the at most $2^k$ assignments of roles to the
mixed items, delete the edges inconsistent with the assigned roles.
Each retained item now has a single role throughout the interval.
In the interval containing $\OPT$, one assignment retains every
positive edge used by an optimum, since each item has at most one
recipient. Unused items may take either role. Thus the greatest feasible
target across all searches is at least $\OPT$. Round its saved point
using the deterministic part of Corollary~\ref{cor:separate}.

In the second case, for a trial target $T$ delete the small edges of
all items mixed at $T/(209+h)$. Test the resulting separated relaxation
at the reduced target
\[
           T'=\frac{209}{209+h}T,
           \qquad \frac{T'}{209}=\frac{T}{209+h}.
\]
At $T=\OPT$, deleting these edges from the assumed allocation costs
each player at most $h\tau$ in value. The remaining value is at least
$\OPT-h\tau=T'$, and the cost cannot increase. Thus the reduced
relaxation is feasible there. In integer units partition the range of
$T$ at $(209+h)v_{ij}+1$. Within each interval the retained edges
and roles are fixed, so the same binary search works with $T'$.
Rounding at the best trial target gives value at least
$T'/209=T/(209+h)\ge\OPT/(209+h)$. The algorithm can try all
$h=0,\ldots,n$, skip failed searches and keep the best allocation.
\end{proof}

The two hypotheses measure different features. The first bounds the
total number of mixed items and gives polynomial time for
$k=O(\log |I|)$. The second allows arbitrarily many mixed items but
limits the loss from discarding their small assignments. Neither
argument gives a uniform constant for unrestricted player-dependent
values.

\section{The cost of scaling all requests uniformly}\label{sec:scaling}

Consider a fixed fractional point. Suppose we choose a matching of
large items and then insist on $y_{ij}=u_{ij}/L$ for all $i\in R$ and
all small items, with one common $L\ge1$. Define
$t_j(R)=\sum_{i\in R}u_{ij}$. Feasibility requires $L\ge t_j(R)$
for every $j$. The following example separates this requirement
from the overlap bound, even when the choice of matching is unrestricted.

\begin{proposition}\label{prop:tuple}
For arbitrarily large $n$, there are feasible fractional points
such that every integral choice of large items requires
$L=\Omega(\log n/\log\log n)$ under uniform scaling of the remaining
requests. There is also a choice with maximum overlap row sum less than two.
\end{proposition}

\begin{proof}
Choose an integer $k$ and use $k$ groups of $k$ players each, denoted
$(g,r)$ with $g,r\in[k]=\{1,\ldots,k\}$. Each group has $k-1$ private
large items of value one accessible to all members of that group.
For each tuple $w\in[k]^k$ create an item of value $k^{1-k}$ accessible
to exactly the $k$ players $(g,w_g)$, one in each group. Allowed edges
have zero cost. Use $T=1$ and take $k$ sufficiently large that
$2D<k^{k-1}$. Here $n=k^k+k(k-1)$, so the inequality holds for fixed $D$ and
for $D=D_n$ as defined below.

Set $p_i=1/k$ for every player and $x_{ih}=1/k$ on every allowed
large-item edge. Each player requests all $k^{k-1}$ incident tuple
items in full, so $z_{ij}=1/k$ on those edges. The request has value
one and every item column sums to one. Indeed, in any feasible
certificate with these allowed edges, every player with $p_i>0$ must
request all her incident tuple items in full because their total
value is exactly one.

At least one player in each group receives no large item. Choose one
such player $(g,w_g)$ per group. Item $w$ is requested in full by all
$k$ of them, forcing $L\ge k$. As $\log n=\Theta(k\log k)$, this proves
the claimed lower bound. Between consecutive sizes of the family, add
ineligible items. They leave the requests unchanged, and the logarithms
of consecutive sizes have ratio tending to one.

Conversely, a choice leaving exactly one
player per group is possible. Any two of these $k$ players share
$k^{k-2}$ tuple items, of total value $1/k$. Their Gram matrix is
\[
               (1-1/k)I_k+(1/k)\one\one^\top ,
\]
whose largest eigenvalue is $2-1/k$. Each row has the same sum $2-1/k$.
Thus Lemma~\ref{lem:service} already gives a half share for these requests.
\end{proof}

This example concerns the use of a single multiplier on given requests.
It gives no hardness bound for the allocation problem. The obstruction
can even occur at the optimum target for a prescribed LP point. Allow
all tuple items to go to any player for free and keep the displayed
fractional point unchanged. After choosing one player per group, divide
the $k^k$ tuple items evenly among those $k$ players. Every player then
has value one, which is optimal by the total item value $k^2$. The
original requests still require $L\ge k$.

\subsection{A matching upper bound for uniform scaling}

\begin{proposition}\label{prop:elementary}
For $n\ge 1$ let $q=4+\ceil{\log_2 n}$, $b=\floor{\log_2 q}$, and
$D_n=\ceil{5q/b}$. Theorem~\ref{thm:marginals} holds with $D=D_n$ by
a deterministic algorithm using only scalar arithmetic, flows, and
matchings. This gives a $2D_n$-approximation respecting the budget.
\end{proposition}

\begin{proof}
Take a point in $P_{D_n}(T)$. Necessarily $m\le n$, since the total
fractional item mass in each row is at least one by
\eqref{eq:choice}--\eqref{eq:mass} and $d_j<1$ for small items.
Use the choice network of Section~\ref{sec:network} and the grid
decomposition of Section~\ref{sec:grid}, counting the direct arcs for
$r$. For a flow $g$ write $\pi_i(g)$ for its flow on $(i,t)$,
or zero if the arc is absent. Define the potential
\[
       \Phi(g)=\sum_{j\in\smset}\prod_{i\in\players}
                  \bigl(1+(q-1)u_{ij}\pi_i(g)\bigr).
\]
Every initial grid flow has
$\sum_i u_{ij}\pi_i(g)\le 1+r 2^{-K}\le 65/64$. Hence its potential is
at most $n\exp((q-1)65/64)$.

At one rounding level, construct the two opposite children together.
Start both at the parent $g$. Process each odd cycle once, choosing
one traversal for the first child and the reverse for the second.
A cycle changes at most two direct arcs, and if two change then their
increments have opposite signs. Interpolating between traversals, each
product in $\Phi$ is affine or a quadratic with nonpositive second
derivative. This is the concavity property used in pipage rounding
with pessimistic estimators~\cite{HO}. It also holds for the sum of
the two children's potentials when the choices are coupled by reversal.
At least one endpoint has sum no greater than at the midpoint.
Choose that endpoint by comparing the two rational sums. At the end,
each child's potential is at most $2\Phi(g)$ and their mean flow is $g$.

At a leaf $F$, concavity of the logarithm gives
$1+(q-1)u\ge q^u$ for $0\le u\le 1$. Consequently, for every small item,
\[
      q^{t_j(R)}\le \Phi(F)\le 2^K n\exp((q-1)65/64).
\]
Since $2^K\le 4096m\le 4096n$ and $(65/64)\log_2 e<3/2$,
\[
  t_j(R)b\le 12+2\log_2 n+\tfrac32(q-1)\le 5q .
\]
Thus $y_{ij}=u_{ij}/D_n$ for $i\in R$ satisfies~\eqref{eq:shares}.
Apply Lemma~\ref{lem:complete} to obtain exact marginals.
The products and sums used in comparisons have polynomial bit length,
and the number of leaves is bounded as in Section~\ref{sec:network}.
\end{proof}

The asymptotic order in Proposition~\ref{prop:elementary} also appears in
the distributed algorithm of de Vos, Wennmann, Baumecker, Maus, and
Schager for unbudgeted Santa Claus~\cite[Theorem~2]{distributed}.
Here the two coupled traversals preserve the mean of every flow arc
while certifying the load bound at every leaf.

\section{Concluding questions}\label{sec:end}

Can one obtain the randomized factor deterministically? One obstacle
is to exploit a player's disappearance from one child in a
deterministic signing procedure. Our block events constrain both
children even when just one keeps the player. Another question is
whether a polynomial-time algorithm can achieve the spectral bound
in Theorem~\ref{thm:exist}. This would also improve the algorithm
for player-dependent values with separated
roles. Finally, how much value can one guarantee in every outcome
while preserving all assignment marginals? A rounding theorem of this
form simultaneously handles every linear cost function.

\section*{Statements and Declarations}
\paragraph{Availability of data and materials.}
This is a theoretical study. All instances used in the proofs are
specified in the article. The numerical bounds in the three tables
are reproducible from the displayed recurrences using rational
arithmetic. No external data set is required.

\paragraph{Use of generative artificial intelligence.}
OpenAI's ChatGPT and Codex were used in developing the algorithms and
proofs, searching the literature, drafting and revising the manuscript,
and writing code to check the numerical bounds and finite examples.

\end{document}